\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\TV}{d_{\rm TV}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{H_2}
\newcommand{\hstar}{h_*}

\newcommand{\Z}{\mathcal Z}
\title[Collatz Cycles Cancel at Random]{Collatz Cycles Cancel at Random:\\ A Sharp Census for $3x+b$}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{20 December 2026}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Collatz Cycles Cancel at Random: A Sharp Census for 3x + b},pdfauthor={C. M. Hong}}
\begin{document}
\begin{abstract}
For every prime $p$ and $b=4^p-3^p$, the shortest primitive cycles of the shortcut $3x+b$ map are positive and have period $2p$. Their number is asymptotic to $\sqrt{2/\pi}\,b/(\log_2 b)^{3/2}$. For all sufficiently large primes these are the only primitive cycles of either sign below period $4p$. We obtain the count by comparing the cancellation factor of a random parity word with the gcd of a uniform residue and the unreduced denominator. The comparison extends to fractional moments below an entropy threshold. Choose a period uniformly in $(N/2,N]$, then a positive cycle uniformly at that period. For a typical period and weight so obtained, almost all cycles with that pair share one quotient after dividing each denominator by its gcd with $\operatorname{lcm}_{1\le i\le N}(2^i-1)$. The quotient identifies the pair among cycles of either sign below twice the period.
\end{abstract}
\maketitle
\raggedbottom

\section{Primitive cycles and cancellation}
For a positive integer $b$ coprime to six let $T_b$ send an even integer $u$ to $u/2$ and an odd integer to $(3u+b)/2$. Call a cycle primitive for $T_b$ if its entries are coprime to $b$. Count it once, using its least period and counting the odd entries as its weight. Let $C_b(n,k)$ count positive primitive cycles of period $n$ and weight $k$. Write $C_{\rm prim}(b,X)$ for the number of primitive cycles of either sign through period $X$.

For $b=7$, the only primitive cycle of either sign with period at most four is
\[
 5\longrightarrow 11\longrightarrow 20\longrightarrow 10\longrightarrow 5.
\]
This is the first case of the family $b=4^p-3^p$. The exact counts of shortest primitive cycles for the first six primes are
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$p$ & 2 & 3 & 5 & 7 & 11 & 13\\
\midrule
Shortest cycles & 1 & 3 & 23 & 245 & $30{,}667$ & $396{,}973$\\
\bottomrule
\end{tabular}
\end{center}
Each has period $2p$ and weight $p$ (Theorem~\ref{window}). Section~\ref{checks} describes the enumeration.

Lagarias \cite[Theorem 3.3, (3.4), p.~43]{Lag} proved that infinitely many parameters $b$ admit more than $b^{1-c_0/\log\log b}$ primitive cycles with a logarithmic period cutoff, for an absolute constant $c_0>0$. His proof selects a divisor of $4^m-3^m$ by averaging. We count cycles for the number itself and identify the entire first range of periods. For example, along prime $p$ with $b=4^p-3^p$ we obtain
\[
 C_{\rm prim}(b,2.2p)=C_b(2p,p)
 \sim \sqrt{2/\pi}\,\frac{b}{(\log_2 b)^{3/2}} .
\]
The equality holds for every prime $p$. The map is deterministic. The asymptotic count compares cancellation for a random parity word with that for a uniform residue. For sufficiently large primes we can replace $2.2p$ by $4p-1$ using the generalized gcd estimate of Corvaja and Zannier \cite{CZ}.

Section~\ref{mersenne} counts whole families of denominators at once. For instance, removing common factors with the first $22$ Mersenne numbers leaves the same quotient for all $32{,}065$ positive cycles of period $22$ and weight $11$. We prove an asymptotic version and show when the quotient also distinguishes this pair of parameters from competing periods and weights.

\subsection*{A rational parametrization}
On rationals of odd denominator let $T(x)=x/2$ for even numerator and $T(x)=(3x+1)/2$ for odd numerator. Use reduced fractions. For a binary word $w=(w_0,\ldots,w_{n-1})$ with $k$ ones put
\[
 B(w)=\sum_{i=0}^{n-1}w_i2^i3^{\sum_{j>i}w_j},\quad
 \Delta=2^n-3^k,\quad D=|\Delta|,\quad G=\gcd(B(w),D).
\]
Composition along $w$ gives $(3^kx+B(w))/2^n$. Its fixed point is $B(w)/\Delta$ with reduced denominator $D/G$. The formula realizes the prescribed parities. Indeed, for left rotation $R$ the identity
\[
 2B(Rw)=3^{w_0}B(w)+w_0\Delta
\]
forces the initial parity and gives the next state. Since $(D,6)=1$ when $k\ge1$, $G$ is constant on rotations. The all-zero word gives zero. Positive nonzero cycles have $\Delta>0$. A primitive word is one that is not a proper power. It gives a cycle of least period $n$, since a shorter period would repeat the parities. Conversely repetition fixes the same point as the underlying block by uniqueness of its affine fixed point. See Lagarias \cite{Lag} for the classical correspondence.

Write $\Omega_{n,k}$ for the uniform law on words of length $n$ and weight $k$. Let $U_D$ be uniform on residues modulo $D$, including zero, and set $H_D=\gcd(U_D,D)$. Write $\TV$ for half the sum of the absolute differences of atom probabilities. Logarithms are natural unless indicated.
\begin{theorem}\label{main}
For $0<\eps<1/2$ there exist $c,C>0$ depending only on $\eps$ such that uniformly for $\eps n\le k\le (1-\eps)n$,
\[
 \TV(G,H_D)\le C e^{-c\sqrt n}.
\]
This holds also for uniform primitive words and for uniform cycles of that least length and weight, counted up to rotation. Moreover, for some $\eta>0$ and each $g\mid D$,
\begin{equation}\label{local}
 \PP(G=g)=\frac{\varphi(D/g)}{D}(1+O_\eps(E_n)) ,
\end{equation}
uniformly in either of the following ranges, with positive constants depending only on $\eps$:
\[
\begin{array}{ll}
 g\le \exp(\eta\sqrt n),& E_n=\exp(-c\sqrt n),\\
 g\le \exp(\eta n/(\log n)^2),& E_n=\exp(-c(\log n)^2).
\end{array}
\]
More precisely, for $\sqrt n\le T\le\eta n/(\log n)^2$ we may take $g\le e^T$ and $E_n=e^{-cn/T}$. Thus for fixed $1/2\le a<1$, the range $g\le\exp(n^a)$ has relative error $O_\eps(\exp(-cn^{1-a}))$ for all sufficiently large $n$. The constants may be decreased between statements.
\end{theorem}
In particular, for \emph{every} set $\mathcal B$ of divisors of $D$,
\begin{equation}\label{model}
 \PP(D/G\in\mathcal B)=\frac1D\sum_{b\in\mathcal B}\varphi(b)
       +O_\eps(e^{-c\sqrt n}).
\end{equation}
The assertion includes the joint law of all prime-power cancellations. It uses no assumptions on the factorization of $D$. For example, the probability that there is no cancellation is $\varphi(D)/D$ up to this absolute error. For any fixed $0<\alpha<1/2$,
\begin{equation}\label{moment}
 \EE\log G=\sum_{p^a\mid D,\ a\ge1}\frac{\log p}{p^a}
             +O_\eps(n e^{-c\sqrt n}),\qquad
 \PP(\log G\ge t)\le \exp(O_\alpha(n^\alpha)-\alpha t)+C e^{-c\sqrt n}.
\end{equation}
Here and below $p$ denotes a prime. The first identity follows by expanding $\log H_D$ into layers and using $\log D\le n\log 3$. For the second use
$\EE H_D^\alpha\le\sum_{d\mid D} d^{\alpha-1}\le\exp(O_\alpha(n^\alpha))$ by the Euler product, since there are $O(n)$ distinct prime divisors and the $j$th is at least $j+1$.

\begin{corollary}[Census]\label{allocation}
Suppose $2^n>3^k$ and the weight is in the range of Theorem~\ref{main}. For $b=D/g$ in either range of \eqref{local},
\begin{equation}\label{count}
 C_b(n,k)=\frac1n\binom nk\frac{\varphi(b)}{D}(1+O_\eps(E_n)).
\end{equation}
In particular every such $b$ has a positive primitive cycle for sufficiently large $n$, uniformly in the stated range.
\end{corollary}
\begin{proof}
Multiplication by $b$ takes a rational cycle of reduced denominator $b$ to a primitive integer cycle of $T_b$ with the same parities. Division by $b$ is the inverse. The number of primitive marked words is $\binom nk(1+O_\eps(e^{-c' n}))$ by the proper-power count below. Use \eqref{local} and divide by $n$. For growth of the main term note that $\varphi(b)/b\ge1/(n+1)$, since the $j$th distinct prime factor is at least $j+1$ and $D$ has at most $n$ prime factors. Also $\binom nk$ grows exponentially, while $\log g=o(n)$. Equation~\eqref{model} still gives an absolute error for proportions over arbitrary sets of denominators.
\end{proof}
This verifies the Primitive Cycles Existence Conjecture of Lagarias \cite[Section 3]{Lag} on the indicated family of parameters. It does not cover every $b$ coprime to six. For other sufficient conditions see Holden \cite[Theorem 1.5]{Holden}.

\subsection*{An explicit family and its first periods}
Put $\xi=\log_3 2$, $m=\lfloor n/2\rfloor$, $B_n=2^n-3^m$. The following result separates the finite period exclusion from the asymptotic estimate.

\begin{theorem}\label{window}
For $b=B_n$ and every $n\ge4$, a primitive cycle of either sign through period $11n/10$ must have period $n$ and weight $m$. For positive cycles the same holds through $6n/5$. If $n=2p$ with $p$ prime, such a cycle exists.

More generally, let $b=B_n/g$ with $g\mid B_n$ in the ranges of \eqref{local} for $\eps=1/4$. For fixed $0<\delta<\xi-1/2$ and sufficiently large $n$,
\[
 C_{\rm prim}(b,(1+\delta)n)=C_b(n,m)
 =\frac1n\binom nm\frac{\varphi(b)}{B_n}(1+O(E_n)).
\]
For positive primitive cycles alone, the exclusion holds for fixed $0<\delta<1-\tfrac12\log_2 3$ and sufficiently large $n$.
\end{theorem}
\begin{proof}
\emph{Exclusion.} Let $b>1$ divide $B_n$ and $J\ge n$ be an integer. We give a finite test. It suffices that
\begin{equation}\label{finite}
 b^2>2^n3^m,\qquad
 b>\max\{3^{n-m},\,2^{J-n}3^m,\,U\},
\end{equation}
where $U=3^{J-m}$ for either sign and $U=2^J/3^m$ for positive cycles only.

A primitive cycle of period $j\le J$ and weight $1\le r\le j$ requires $2^j\equiv3^r\bmod b$. Also $2^n\equiv3^m\bmod b$, with both bases units. If $j<n$ and $r\ge m$, the product $2^{n-j}3^{r-m}$ is congruent to one but lies strictly between one and $b$, since it is at most $3^{n-m}$. If $j<n$ and $r<m$, then $2^j\ge b$ since $3^r<b$. Now $2^{n-j}3^r\equiv3^m\bmod b$. Both sides are below $b$, the left being at most $2^n3^m/b$. Equality is impossible by parity.

For $j\ge n$ and $r<m$, the product $2^{j-n}3^{m-r}$ is congruent to one and strictly between one and $b$. For $j\ge n$ and $r\ge m$,
\[
 2^{j-n}\equiv3^{r-m}\pmod b .
\]
Both powers are below $b$ by \eqref{finite}, using $3^r<2^j$ for the positive case. Equality forces $j=n$, $r=m$. This weight gives positive sign.

For the general asymptotic claim, $b=2^{n-o(n)}$. With $J=\lfloor(1+\delta)n\rfloor$, each required inequality in \eqref{finite} follows by comparing exponents in the stated ranges of $\delta$. Corollary~\ref{allocation} supplies the count and existence.

For $g=1$ and $n\ge20$, $B_n>(15/16)2^n$ since $(\sqrt3/2)^{20}<1/16$. Thus $B_n^2>2^n3^m$. For the two cutoffs take $J=\lfloor11n/10\rfloor$ or $\lfloor6n/5\rfloor$, respectively. The three entries of the maximum, divided by $2^n$, are bounded in the two cases by the largest of
\[
 \sqrt3(3^{3/5}/2)^n,\qquad
 (2^{1/5}\sqrt3/2)^n,\qquad
 \sqrt3(2^{1/5}/\sqrt3)^n .
\]
Each decreases and is below $15/16$ at $20$. For $4\le n<20$ the following exhaustive integer check completes the exclusion. The supplement also checks all $n$ through $240$.
\begin{verbatim}
for n in range(4,20):
    m = n//2
    b = 2**n - 3**m
    for j in range(1,6*n//5+1):
        for r in range(1,j+1):
            if (2**j-3**r) % b == 0 and (10*j <= 11*n or 2**j > 3**r):
                assert (j,r) == (n,m)
\end{verbatim}

\emph{Existence for every prime.}
Let $n=2p$, $b=4^p-3^p$, and write $\omega(b)$ for the number of distinct prime divisors. For $q\mid b$ prime, the order of $4/3$ modulo $q$ is $p$, since $4-3=1$. Thus $q\ge2p+1$ for odd $p$, and this also holds for $p=2$ since $b=7$. Consequently $(2p+1)^{\omega(b)}\le b<4^p$, so $\omega(b)<p$.

Choose any $\omega(b)<L\le p$ and fix any binary suffix $z$ of length $2(p-L)$ and weight $p-L$. In the next display powers of bits denote repetition. Consider the $L^2$ distinct words
\[
 w=1^a\,0\,1^{L-1-a}\,0^c\,1\,0^{L-1-c}\,z,
 \qquad 0\le a,c<L .
\]
The first block of length $L$ has a unique zero and the second has a unique one. By the composition rule,
\[
 B(w)=3^{p-L}\big(3^L+2^a3^{L-a}-3\cdot2^L+2^{L+c}\big)+4^L B(z).
\]
Modulo each $q\mid b$ prime, at least one of $2/3$ and $2$ has order divisible by $p$, since the order of their product $4/3$ divides the least common multiple of the two orders. Fixing the other coordinate, the corresponding $L$ values of $B(w)$ are distinct modulo $q$. Thus at most $L$ pairs are lost to each prime, leaving at least $L(L-\omega(b))>0$ pairs with $\gcd(B(w),b)=1$.

Every surviving word realizes a rational cycle of reduced denominator $b$. A proper repetition with repetition count $t>1$ would have denominator at most $2^{2p/t}-3^{p/t}<b$, by the fixed point of its shorter block. Thus all these words have least period $2p$. Counting suffixes and allowing at most $2p$ marks per cycle even gives
\begin{equation}\label{grid}
 C_b(2p,p)\ge\frac{L(L-\omega(b))}{2p}\binom{2(p-L)}{p-L}.
\end{equation}
Taking $L=p$ gives existence without factoring $b$ by testing at most $p^2$ numerators. Taking the least $L$ with $(2p+1)^L>4^p$ gives the elementary lower bound $2^{2p-O(p/\log p)}$ by the central binomial estimate.
\end{proof}

\subsection*{Separation of periods}\label{separation}
The following observation extends the period cutoff at the cost of an ineffective threshold. It will also allow the removal of Mersenne factors in Section~\ref{mersenne}. Fix $\tau>0$ and $A\ge1$. For all sufficiently large $n$, suppose
\[
  1\le k<n,\qquad 2^n>3^k,\qquad c\mid 2^n-3^k,\qquad c>2^{(1/2+\tau)n}.
\]
Then every solution to $c\mid 2^j-3^r$ with $1\le r\le j\le An$ is an integer multiple $(j,r)=l(n,k)$. In particular for $j<2n$ only $(n,k)$ occurs.

Indeed, if $nr\ne jk$, the rationals $u=2^n3^{-k}$ and $v=2^j3^{-r}$ are multiplicatively independent. They belong to the fixed group of units generated by $2,3$ and have logarithmic heights $O_A(n)$. The generalized gcd estimate of Corvaja and Zannier \cite[Corollary 1, (1.3)]{CZ} gives, uniformly for these pairs,
\[
 \log\gcd(|2^n-3^k|,|2^j-3^r|)=o_A(n).
\]
In fact the nonarchimedean terms outside $2,3$ in their sum of logarithmic negative parts give exactly the negative of this logarithm. All remaining terms are nonpositive. For each fixed error tolerance the finitely many exceptional pairs have bounded $n$ by unique factorization. This contradicts the size of $c$.

If $nr=jk$, put $d=\gcd(n,j)$. B\'ezout's identity applied to the two congruences gives $2^d\equiv3^{kd/n}\bmod c$, with $kd/n$ integral. Since $0<2^d-3^{kd/n}<2^d$, we have $d>n/2$ and hence $d=n$. This proves the assertion. For $k/n<1/2$ we have $D\ge 2^n-3^{n/2}$. For $1/2\le k/n<\xi$ use \eqref{baker} below. Since $\log g=o(n)$, every parameter in Corollary~\ref{allocation} satisfies $b=2^{n-o(n)}$. Thus for sufficiently large $n$ that corollary counts \emph{all} primitive cycles of either sign through period $2n-1$ at that parameter.

\begin{corollary}\label{asymp}
For $b=B_n$ and all sufficiently large $n$,
\[
 C_{\rm prim}(b,2n-1)=C_b(n,m)=
 \sqrt{\frac{2}{\pi}}\frac{\varphi(b)}{(\log_2 b)^{3/2}}\bigl(1+O(1/n)\bigr).
\]
For $n=2p$ with $p$ prime, $\varphi(b)$ may be replaced by $b$ with relative error $O((\log p)/p)$.
\end{corollary}
\begin{proof}
Stirling's formula gives $\binom nm=2^n\sqrt{2/(\pi n)}(1+O(1/n))$ and $B_n=2^n(1+O((\sqrt3/2)^n))$. Apply the separation argument above and Theorem~\ref{window} with the first error. For $b=4^p-3^p$ every prime $q\mid b$ has $\ord_q(4/3)=p$, since order one would imply $q\mid 4-3$. Thus $q\equiv1\bmod p$ and, listing the distinct primes increasingly, $q_i\ge ip+1$. By the proof of Theorem~\ref{window} there are fewer than $p$ of them, so $1-\varphi(b)/b\le\sum_i1/q_i=O((\log p)/p)$.
\end{proof}
\noindent\emph{Finite range.} The exact equality $C_{\rm prim}(B_n,2n-1)=C_{B_n}(n,m)$ also holds for every $4\le n\le800$ and for $n=2p$ with $p$ any prime below $1000$. In particular, for each of these primes all primitive cycles of either sign below period $4p$ have period $2p$ and weight $p$. Section~\ref{checks} gives the finite verification. The asymptotic proof gives no explicit threshold connecting these ranges to all larger $n$.

As $p\to\infty$, the prime subsequence gives a lower bound of order $b/(\log b)^{3/2}$ at a period cutoff $(1+\delta')\log_2 b$ for any fixed $\delta'>0$, since $n/\log_2 b\to1$. This improves the size of the lower bound in \cite[Theorem 3.3]{Lag} and specifies the parameters, least period and weight. For this comparison we use the base-two scale of the proof on p.~43 of \cite{Lag}. Its display (3.4) prints $\log k$ without a base. Our count does not address periods $2n$ and above.

\subsection*{Relation to previous work}
Lagarias \cite[Sections 2 and 4]{Lag} gives the rational-cycle correspondence and studies $F(n,M)$, the maximum number of elements of the length-$n$ numerator set in one residue class modulo $M$. Write $H_2(x)=-x\log_2x-(1-x)\log_2(1-x)$. His Theorem 4.1 gives
\[
 F(n,M)\le
 \begin{cases}
 2n\,2^n/M^\xi,&1<M\le 3^n,\\
 n+1,&M>3^n
 \end{cases}
 \qquad ((M,3)=1).
\]
His Theorem 4.2 improves the estimate to $2n^4 2^n/M$ when $(M,6)=1$ and $1<M\le 2^{\alpha_c n}$, with
$\alpha_c=(1-H_2(\xi))/(2-H_2(\xi))\simeq0.0476594$. These are bounds on the largest residue count across weights. Lemma~\ref{large} adapts the reconstruction argument of his Theorem 4.1 to a fixed weight. Our fixed-weight question concerns the joint divisibilities of the numerator by factors of $D$.

Sharma \cite[Section 5, Theorem 5.3, (21)--(22)]{Sharma} bounds the number of positive compositions of $K$ into $r$ parts with a specified exact reduced denominator, in the range $r\le K\le r\log_2 3$. In our notation these correspond to length $n=K$, weight $k=r$ words starting in a one, with $3^k>2^n$. His Theorem 5.3 uses cyclic deletion. For comparison, his elementary numerator count \cite[Proposition 5.5, (26)]{Sharma} bounds the number of these compositions with reduced denominator $b\mid D$ by
\[
 \min\left\{\binom{n-1}{k-1},\ \frac{k^2 b\,3^{k-1}}{3^k-2^n}\right\}.
\] Our formula \eqref{model} gives proportions with absolute error for arbitrary sets of denominators on either side of the sign change. Corollary~\ref{allocation} specializes to positive cycles on the other side, $2^n>3^k$. The estimates are complementary, particularly for small denominators where our error can exceed the main term.

A finite census in \cite[Section 8.1, Table 6]{Span} compares observed denominator counts for coprime period and weight through period $30$ in a restricted weight range with the prediction $\varphi(b)/D$. Theorem~\ref{main} gives asymptotic error bounds for the distribution and does not require coprimality of $n$ and $k$.

Tao \cite{Tao} discusses a heuristic probability $1/q$ of divisibility in a cycle equation. Our conclusions concern the full distribution on divisors, with insufficient precision to establish that heuristic at the full modulus.

The online manuscripts \cite{Fixed,Flip,Amplify} treat individual numerator congruences. Lemma~\ref{flip} reproduces the fixed-weight argument of \cite[Theorem 2]{Flip}. The wider range in \cite[Theorem 3(4)]{Amplify} comes with relative error $\exp(-\Omega((\log n)^2))$ at the stated outer scale. We use this method for the second range of \eqref{local}. The first range follows directly from total variation. The growth laws in \cite{Clock} use ordinary periods, which count the halving after an odd update separately. We use shortcut periods throughout. We give the proofs of the parity, amplification, deletion and permutation estimates here. The online manuscripts are cited for attribution and comparison. No assertion below requires an unproved estimate from them.

The proof passes from individual congruences to the entire gcd by stopping inclusion--exclusion at a product threshold. Section~\ref{moments} uses weighted inversion to control the contribution of rare large cancellations. The distinction between primitive words and repetitions becomes essential at high moment orders. Section~\ref{average} averages over weights. Its main point is that a single family of probability measures describes all fixed interior biases, with an explicit rate in total variation.

\section{Two estimates for individual divisors}
The estimates in this section are versions of existing arguments. Write $\theta=k/n$, $\rho=\max(\theta,1-\theta)$ and $\lambda=1-2\theta(1-\theta)(1-\cos(\pi/13))$.
\begin{lemma}[Pair flipping, cf.\ \cite{Flip}]\label{flip}
For $w$ uniform in $\Omega_{n,k}$ in the range of Theorem~\ref{main}, $d\ge5$ coprime to $6$, and any residue $a$,
\[
 \left|\PP(B(w)\equiv a\bmod d)-1/d\right|
 \le (n+1)\lambda^{\lfloor\lfloor n/2\rfloor/(\lceil\log_4 d\rceil+1)\rfloor}.
\]
\end{lemma}
\begin{proof}
First take independent bits of mean $k/n$. Group consecutive positions into pairs starting at $0$, leaving the last bit unpaired if necessary. Condition on all pair sums $X_j$ and any last bit. In a pair of sum one the two orientations are equiprobable and independent between pairs. Their contributions to $B$ differ in absolute value by $4^j3^{S_j}$, where $S_j$ is the number of ones to the right of the pair. Earlier terms are unchanged.

Fix a nonzero frequency $a'\bmod d$. Expose the sums from right to left. Immediately before drawing $X_j$, the nonzero phase residue $y_j=a'4^j3^{S_j}\bmod d$ is known. Use its representative of least absolute value. The transition is
$4y_{j-1}\equiv 3^{X_j}y_j\bmod d$. If both representatives have magnitude below $d/13$, equality holds over the integers. Thus $b=\lceil\log_4 d\rceil+1$ consecutive phases cannot all be that small. Otherwise the first exposed representative in that block would be divisible by $4^{b-1}$, because every multiplier $3^{X_j}$ is odd.

A sum-one pair contributes a factor $|\cos(\pi y_j/d)|$ to the conditional Fourier modulus. Other factors are at most one. In each complete block of $b$ pairs stop at the first phase with $|y_j|\ge d/13$. The current sum is independent of previously exposed data and equals one with probability $2\theta(1-\theta)$. Conditional on the incoming data the expected product in the block is at most $\lambda$, since the other factors are bounded by one. Iterating conditional expectations gives $\lambda^{\lfloor\lfloor n/2\rfloor/b\rfloor}$. The event of total weight $k$ is determined by the sums and the leftover bit. Inserting its indicator before taking absolute values preserves the bound. Conditioning costs at most $n+1$ since $k$ is a binomial mode. More explicitly, write $E_k$ for the weight event and $e_d(z)=\exp(2\pi iz/d)$. Averaging over orientations first gives
\[
 \left|\EE[\ind_{E_k}e_d(a'B)]\right|
 \le\EE\left[\ind_{E_k}\prod_{j:X_j=1}|\cos(\pi y_j/d)|\right]
 \le\lambda^{\lfloor\lfloor n/2\rfloor/b\rfloor}.
\]
In the inverse transform the zero frequency is the uniform term. Each of the other $d-1$ terms has coefficient of modulus $1/d$, proving the claim.
\end{proof}
\begin{lemma}[Short block, cf.\ \cite{Lag}]\label{large}
In the same weight range, for $d\mid D$, $d>1$,
\[
 \PP(d\mid G)\le (n+1)\rho^{\lfloor\log_3 d\rfloor}.
\]
\end{lemma}
\begin{proof}
Fix the suffix $v$ following a prefix $u$ of length $m=\lfloor\log_3 d\rfloor$. Its weight fixes that of $u$. The identity
$B(uv)=3^{|v|_1}B(u)+2^mB(v)$ prescribes $B(u)$ modulo $d$. Since $0\le B(u)\le3^m-2^m<d$ (maximize with all ones), it prescribes $B(u)$ exactly. At fixed weight this determines $u$ since $B(u)$ modulo two gives the first bit and the recursion then recovers the rest. Under independent bits of mean $k/n$ each prescribed prefix has probability at most $\rho^m$. Sum over suffixes and condition on the weight as above.
\end{proof}

\section{From congruences to the full common factor}
\begin{proof}[Proof of the total variation assertion of Theorem~\ref{main}]
For $Y\ge 2$ put $b_Y=\lceil3\log_4Y\rceil+1$ and
\[
 E_Y=(n+1)\lambda^{\lfloor\lfloor n/2\rfloor/b_Y\rfloor},\qquad
 R_Y=Y^{-\alpha}\sum_{d\mid D}d^{\alpha-1}\quad (0<\alpha<1/2).
\]
Lemma~\ref{flip} gives for $d\mid D$, $d\le Y^3$,
\begin{equation}\label{small}
 |\PP(d\mid G)-1/d|\le E_Y,\qquad\PP(d\mid H_D)=1/d.
\end{equation}
The case $d=1$ is exact. There are at most $n$ distinct prime factors of $D$ since each is at least five and $D\le3^n$. By Lemma~\ref{large} and a union bound the sum of the two probabilities of having any prime divisor exceeding $Y$ is at most
\[
 A_Y=n\left((n+1)\rho^{\lfloor\log_3Y\rfloor}+Y^{-1}\right).
\]

For $Z=G,H_D$ discard all prime factors above $Y$, with their full powers, to form $Z_0$. The sum of the two distances incurred is at most $A_Y$. For $g\mid D$, $g\le Y$, let $\mathcal P_g$ consist of primes $p\le Y$ dividing $D/g$. Then
\[
 \ind_{Z_0=g}=\ind_{g\mid Z}\prod_{p\in\mathcal P_g}(1-\ind_{gp\mid Z}).
\]
This formula includes primes already dividing $g$. Expand in increasing prime order, stopping a branch as soon as the product $a$ of selected primes exceeds $Y$. The unexpanded factors lie in $[0,1]$. Each subset gives one squarefree product, so the total pointwise error from stopped branches is bounded by
\[
 \sum_{\substack{Y<a\le Y^2\\a\mid D/g}}\ind_{ga\mid Z}.
\]
Indeed, each stopped subset is uniquely determined by its selected primes up to the crossing, and on $g\mid Z$ the selected indicators require $ga\mid Z$. Completed terms have $a\le Y$ and are signed indicators of $ga\mid Z$.

For $G$ the expected error for $g$ is at most $Y^2 E_Y+R_Y/g$ by \eqref{small}, using $1/a\le Y^{-\alpha}a^{\alpha-1}$ for $a>Y$. For $H_D$ the $Y^2 E_Y$ term is absent. Completed terms differ in expectation by at most $Y E_Y$ in total for this $g$. Summing gives a small-atom absolute error sum at most $2Y^3 E_Y+2(1+\log Y)R_Y$. The model tail above $Y$ is at most $R_Y$ by Markov's inequality. For two probability laws the total variation is bounded by the sum of small-atom errors plus the tail of the second law, by summing the positive differences in its favour. Thus for marked words
\begin{equation}\label{explicit}
 \TV(G,H_D)\le A_Y+2Y^3 E_Y+(3+2\log Y)R_Y.
\end{equation}
With $\alpha=1/3$, $Y=\exp(\eta\sqrt n)$ and $\eta>0$ small enough depending on $\eps$, the three terms are $O_\eps(e^{-c\sqrt n})$. Indeed $\log E_Y\le\log(n+1)-c_\eps' n/\log Y$ for large $n$, and $\log R_Y\le-(\log Y)/3+O(n^{1/3})$ as in \eqref{moment}.

Finally let $p_0=k/n$ and $h(u)=-u\log u-(1-u)\log(1-u)$. Words with a proper period have count at most $n\exp(nh(p_0)/2)$ by summing over possible repeat lengths. The total count is at least $\exp(nh(p_0))/(n+1)$ by the binomial mode argument. Conditioning on primitivity thus costs exponentially little. Each primitive rotation class has $n$ marks and the same $G$ at every mark.
\end{proof}

\subsection*{An explicit scale}
For $n=10^{10}$ and $k=n/2$, \eqref{explicit} gives $\TV(G,H_D)<10^{-29}$. Take $\log Y=1500$, $\alpha=1/10$. Since the $j$th distinct prime factor is at least $2j$ and at least five, the logarithm of the Euler product bounding $R_Y Y^\alpha$ is at most
\[
 \frac{2^{\alpha-1}n^\alpha}{\alpha(1-5^{\alpha-1})}<71.
\]
Here we used $-\log(1-x)\le x/(1-x)$ and $\sum_{j\le n}j^{\alpha-1}\le n^\alpha/\alpha$. Hence $R_Y<e^{-79}$. Also $b_Y=3248$, $\lambda<0.986$, $2Y^3 E_Y<e^{-16000}$ and $A_Y<e^{-800}$. This deliberately large example illustrates how far the proof is from the small cases in the census.

\subsection*{From total variation to a relative census}
For the first range of \eqref{local}, apply total variation to the singleton $\{g\}$. As in Corollary~\ref{allocation}, the model mass is
\[
 \frac{\varphi(D/g)}D=\frac1g\prod_{p\mid D/g}(1-1/p)\ge\frac{1}{g(n+1)}.
\]
Thus the relative error is at most $C(n+1)g e^{-c\sqrt n}$. Choosing $\eta<c$ and decreasing the exponent in the error proves the first range.

For the second range we need a relative estimate at individual divisors. We adapt the argument of \cite[Theorems 1--3]{Amplify}, retaining a second estimate for weighted inversion.

\begin{lemma}\label{amp}
In the weight range of Theorem~\ref{main}, set $e(1)=0$ and write $e(d)=|\PP(d\mid G)-1/d|$ for $d\mid D$, $d>1$. In either the marked or primitive ensemble, there exist $\kappa,c_1>0$ depending only on $\eps$ such that
\[
 e(d)\ll_\eps d^{-1}\exp(-c_1n/\log d),
 \qquad d\le\exp(\kappa n/(\log n)^2).
\]
In addition, for every fixed $0<\sigma<1$ there is a $\lambda_1>0$ depending on $\sigma,\eps$ such that
\[
 e(d)\ll_{\eps,\sigma} n d^{-1+\sigma},\qquad d\le\exp(\lambda_1 n).
\]
\end{lemma}
\begin{proof}
Take $d>1$ and use the notation and exposure order of Lemma~\ref{flip}. At phase $y$ and pair sum $X$ the multiplier in the majorant is $Z=|\cos(\pi y/d)|^{\ind_{X=1}}$ and the next phase is $y'=3^Xy/4$ modulo $d$. For each sum the move permutes nonzero residues. Let $R$ denote the nonnegative matrix of these transitions weighted by $Z$ and averaged over the sum. Explicitly, for $y,z\ne0$ modulo $d$,
\[
 R_{yz}=\sum_{a=0}^2 \binom2a\theta^a(1-\theta)^{2-a}
 |\cos(\pi y/d)|^{\ind_{a=1}}\ind_{4z\equiv3^ay\bmod d}.
\]
For each $a$ the indicator is a permutation matrix. Multiplying its rows by factors in $[0,1]$ and averaging gives row and column sums at most one. For $m=\lfloor n/2\rfloor$ write $F_m=\mathbf 1^\top R^m\mathbf 1$. For a fixed starting residue $y$, $(R^m\mathbf 1)_y$ is the expected product of the $m$ factors, by conditioning on the first transition. The initial frequency multiplier is a unit even after fixing an unpaired bit. Thus summing these products over nonzero frequencies counts each starting residue exactly once. Inserting the weight-$k$ indicator before taking absolute values is valid since the sums and leftover bit determine it. Fourier inversion and the binomial mode bound therefore give
\[
 d\,e(d)\le(n+1)F_m
\]
for all marked words. Here the sum over the initial frequencies is taken before estimating the resulting mass. This avoids a loss of order $d$ from a worst-frequency estimate.

Call a phase a hit if $|y|\ge d/13$. The conditional mean of $Z$ is at most a fixed $\lambda_0<1$ at hits, uniformly in $\theta$, and at most one elsewhere. Take $l=\lceil\log_4 d\rceil+1$. In $l$ phases there must be a hit. Otherwise $4y'=3^Xy$ over the integers in all $l-1$ interior transitions, forcing $4^{l-1}\mid y_{\rm first}$, which is impossible.

Fix the $l-1$ interior sums $X_0,\ldots,X_{l-2}$ in exposure order. We count starts with fewer than $K$ hits, for an integer $K\ge1$. Write
\[
 4y_{i+1}=3^{X_i}y_i+d e_i,\qquad 0\le i\le l-2.
\]
The centered convention gives $|e_i|<13/2$, hence at most twelve nonzero choices. If both endpoints are below threshold then $e_i=0$. At most $2(K-1)$ positions can therefore be nonzero. The signed list of these positions and values determines the starting phase, since
\[
 4^{l-1}y_{l-1}=3^{\sum_i X_i}y_0
       +d\sum_{i=0}^{l-2}4^i e_i\,3^{\sum_{j=i+1}^{l-2}X_j}.
\]
Indeed reduce modulo $4^{l-1}$. The coefficient of $y_0$ is odd and the centered interval contains $d\le4^{l-1}$ integers. No coprimality between $y_0$ and $d$ is needed. Thus, with out-of-range binomial coefficients zero, the exceptional count is at most
\begin{equation}\label{records}
 \sum_{i=0}^{2(K-1)}\binom{l-1}{i}12^i\le(Cl)^{2K}.
\end{equation}
This counts possible records for a fixed path. There is no factor for the number of paths when averaging over their probability law.

Writing $N$ for the hit count in the block, $\prod Z/\lambda_0^N$ has expectation at most one at each fixed start. Indeed each hit indicator is known before its own pair sum is drawn, so each normalized factor has conditional expectation at most one. On $N\ge K$ the expected contribution of $\prod Z$ is thus at most $\lambda_0^K$. At the start of a block the incoming mass vector $\mathbf 1^\top R^t$ has entries at most one. Summing over starts with $N<K$ for each path gives
\begin{equation}\label{rec}
 F_{t+l}\le \lambda_0^K F_t+(Cl)^{2K},\qquad F_{t+l}\le\lambda_0 F_t .
\end{equation}
The latter uses the compulsory hit.

Put $u=\log F_t$ when $F_t>0$ and $L=\log(Cl)$, increasing $C$ so that $L\ge1$. While $u\ge C_0L$ choose $K=\lfloor u/(4L)\rfloor$. The first term of \eqref{rec} is at most $e^{u-c_0u/L}$ for some $0<c_0<1/4$ and the second is at most $e^{u/2}$. With $C_0$ sufficiently large their sum is at most $e^{u-c_0u/(2L)}$. Starting with $F_0=d-1$, after $O(L^2)$ blocks we have $\log F_t\le C_0 L$, and $O(L)$ further blocks give $F_t\le1$. The total cost to this point is $O_\eps(l(\log(Cl))^2)$ steps. Choosing $\kappa$ small enough leaves at least $n/5$ steps for large $n$, hence $\gg n/\log d$ complete blocks. The second inequality of \eqref{rec} gives the first bound, since $n/\log d\gg(\log n)^2$ absorbs the factor $n+1$. Incomplete blocks cannot increase $F_t$.

For the second estimate choose $0<\gamma<1/4$ with
$H_2(2\gamma)+2\gamma\log_2 12<\sigma$. Put $K=\lfloor\gamma l\rfloor$ for sufficiently large $d$. Bounding the sum in \eqref{records} by $2^{l(H_2(2\gamma)+2\gamma\log_2 12)}$ gives at most $d^{\sigma/2}$ since $l=\tfrac12\log_2 d+O(1)$ and the exponent inequality is strict. Replace the additive term of \eqref{rec} by this sharper count. As $\lambda_0^K\le d^{-c_\gamma}$, a fixed number of blocks takes $F_t$ from $d-1$ to $O(d^{\sigma/2})$ by geometric summation. These blocks fit if $\lambda_1$ is small enough. For bounded $d$ enlarge the implied constant. Finally the exponentially small cost of conditioning on primitivity, proved above, can be absorbed in both estimates by decreasing $\lambda_1$ and $c_1$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
Take $\sqrt n\le T\le\eta n/(\log n)^2$, $Y=e^T$, $g\le Y$, and let $A\ge3$ be a fixed integer with $A\log(1/(1-\eps))\ge3\log3$. Choose $A\eta\le\min(\kappa,1)$ and put $F=e^{-c_1 n/(AT)}$. Thus $e(d)\ll F/d$ for $d\le Y^A$ dividing $D$. In the stopped expansion above, every modulus $ga$ is at most $Y^3$. The completed terms now cost at most
\[
 \sum_{a\mid D/g,\ a\le Y} e(ga)\ll (1+\log Y)F/g .
\]
The stopped terms cost $O(R_Y/g)$ for the two laws together since $\PP(ga\mid G)\ll1/(ga)$ and $\PP(ga\mid H_D)=1/(ga)$.

If the small-prime part equals $g$ while the full value differs, then $gp$ divides that value for some prime $p\mid D$, $p>Y$. For $gp\le Y^A$ the cost per prime is $O(1/(gY))$ by Lemma~\ref{amp}. For larger $gp$, Lemma~\ref{large} bounds the word probability by $2(n+1)Y^{-3}$, and the model probability is at most $Y^{-3}$. There are at most $n$ primes. Dividing by the model atom, the relative error is
\[
 \ll (n+1)\big((1+\log Y)F+R_Y+n/Y+n(n+1)Y^{-2}\big).
\]
Use $R_Y\le Y^{-1/3}\exp(O(n^{1/3}))$. The proper-power probability is exponentially small in $n$, and division by the model mass costs at most $(n+1)Y=e^{o(n)}$. Since $T\ge n/T$ and $n/T\gg(\log n)^2$, all polynomial factors can be absorbed by decreasing $c$. This proves the interpolated range and the primitive assertions.
\end{proof}

\section{Fractional moments and the entropy threshold}\label{moments}
Here we restrict to positive cycles with $1/2\le\theta=k/n<\xi$. Put $h=H_2(\theta)$ and $h_*=H_2(\xi)=0.949955527\ldots$. Let $P$ be the law of $G$ for all marked words or for primitive marked words at this weight. Write $Q$ for the law of $H_D$, and put
\[
 M_s=\EE H_D^s=\frac{1}{D}\sum_{g\mid D}g^s\varphi(D/g),\qquad
 R_s(n)=
 \begin{cases}
 \sqrt n,&0<s<1/2,\\
 n^{1-s}/\log(2n),&1/2\le s<1 .
 \end{cases}
\]
The total variation estimate alone cannot control these moments. A very small probability may be multiplied by a power of a cancellation of exponential size.

\begin{theorem}\label{law}
Fix $0<s<1$. For some $c,\eta>0$ depending on $s$, uniformly over these weights and in both ensembles,
\begin{equation}\label{wcompare}
 \sum_{\substack{g\mid D\\g\le 2^{\eta n}}}g^s|P(g)-Q(g)|
 \ll_s M_s\exp(-c R_s(n)).
\end{equation}
For every fixed $\nu>0$ the cutoff can be removed whenever $h\ge s+\nu$, with constants allowed to depend on $\nu$. In particular for $s<h_*$ the estimate holds without a cutoff throughout the stated range and
\[
 \EE G^s=M_s(1+O_s(e^{-c R_s(n)})).
\]
At the weight-dependent endpoint $\EE G^h\le 2^{O(n/\log(2n))}$.
\end{theorem}
The model moment depends on $D$. When the cutoff can be removed, weighting both laws by $g^s$ and normalizing to mass one gives total variation $O(e^{-c R_s(n)})$ by the triangle inequality.

\subsection*{Deleting a suffix}
We adapt the cyclic deletion idea of \cite[Theorem 5.3]{Sharma} to $3^k<2^n$. The sign ensures that the numerator of a suitable suffix fits below its chosen modulus.
\begin{lemma}\label{entropy}
For $d\mid D$ and $h=\HH(\theta)$ one has
\[
 \PP(d\mid G)\ll n^3 d^{-h}
\]
in either ensemble.
\end{lemma}
\begin{proof}
First use all words. Rotate at a minimum of the partial sums of $w_i-\theta$. In that rotation every prefix has nonnegative centered sum and every suffix has nonpositive centered sum. Put
\[
 L=\max(0,\lfloor\log_2 d\rfloor-\lceil\log_2(n+1)\rceil)
\]
and split the rotation as $vu$ with $|u|=L$. For the bit at position $i$ of $u$, there are at most $\theta(L-1-i)$ ones to its right. Since $3^\theta\le 2$ we have $0\le B(u)\le L2^{L-1}<d$ for $L>0$. For $L=0$ use $B(u)=0$.
Given $v$, the weight of $u$ is fixed. The congruence
\[
 0\equiv 3^{|u|_1}B(v)+2^{n-L}B(u)\pmod d
\]
determines $B(u)$ exactly. At fixed weight this recovers $u$ bit by bit. Parity gives its first bit, whose contribution is either zero or $3^{|u|_1-1}$, and removing that term and halving gives the numerator of the remaining word.

There are at most $2^{(n-L)h}$ choices for $v$, since it has at least $\theta(n-L)$ ones and $\theta\ge1/2$. Indeed each such word has Bernoulli-$\theta$ probability at least $2^{-(n-L)h}$. Allow $n$ choices of mark and divide by $\binom nk\ge 2^{nh}/(n+1)$, using the binomial mode. This gives the bound since $2^L\ge d/(4(n+1))$. Proper powers number at most $n2^{nh/2}$ by summing over the repetition count. Thus conditioning on primitivity increases the upper bound by at most a constant, absorbing small lengths separately.
\end{proof}

For $0<t\le h$ it follows immediately that
\begin{equation}\label{end}
 \EE G^t\ll n^3\sum_{d\mid D}d^{t-h}\le Cn^3\tau(D).
\end{equation}
Here $\tau(D)$ is the divisor count, and $\log\tau(D)=O(n/\log(2n))$ follows by splitting the primes at $\sqrt n$. The smaller primes contribute $O(\sqrt n\log(2n))$ to the logarithm. For larger primes the sum of their exponents is $O(n/\log(2n))$. This proves the endpoint even at the weight-dependent exponent $h$.

\subsection*{Weighted inversion}
\begin{proof}[Proof of Theorem~\ref{law}]
Put $e(1)=0$ and let $\mu$ be the M\"obius function. For any cutoff $Y$ the left side of \eqref{wcompare} with cutoff $Y$ is at most
\[
 \sum_{d\mid D} W_Y(d)e(d),\qquad
 W_Y(d)=\sum_{\substack{g\mid d\\g\le Y}}g^s|\mu(d/g)|.
\]
Indeed, invert the divisibility probabilities at each $g$ and apply the triangle inequality. Write $W=W_\infty$. The full weights satisfy
\begin{equation}\label{prod}
 \sum_{d\mid D}\frac{W(d)}d
 \le M_s \prod_{p\mid D}(1+2/(p-1))
 \ll (n+1)^2 M_s .
\end{equation}
To see this, the Euler factor on the left at $p^v\Vert D$ is
$1+\sum_{i=1}^v (p^{is}+p^{(i-1)s})/p^i$.
The corresponding factor of $M_s$ has a minus sign in place of the plus sign by telescoping the divisibility probabilities for $p^i$. Equivalently put $A=\sum_{i=0}^{v-1} p^{i(s-1)}$. The factors are $\sum_{i=0}^v p^{i(s-1)}\pm A/p$. Their ratio is at most $(p+1)/(p-1)$, equal to $1+2/(p-1)$. Multiplying this last bound gives $O((n+1)^2)$ by ordering the distinct primes. For $0<u<1$ we also have
\begin{equation}\label{rank}
 M_u\le \sum_{d\mid D} 2^{\omega(d)}d^{u-1}\le \exp(O_u(n^u)),
\end{equation}
where $\omega$ counts distinct primes. Indeed $Q(d)\le1/d$, and the logarithm of the Euler product is $O_u(\sum_{p\mid D}p^{u-1})$ by summing a geometric series at each prime. Order the primes as above. The constants are uniform for $u$ in compact subintervals of $(0,1)$.

Write $V=\kappa n/(\log n)^2$ with $\kappa$ from Lemma~\ref{amp} and take
\[
 T=\begin{cases}\sqrt n,&s<1/2,\\ A n^s\log(2n),&s\ge1/2,\end{cases}
\]
where $A$ is a sufficiently large constant depending on $s$. Eventually $T<V$. For $\log d\le T$, the first estimate in Lemma~\ref{amp} and \eqref{prod} give a contribution $\ll(n+1)^2 M_s e^{-c_1 n/T}$, which suffices.

For $T<\log d\le V$ we use $e(d)\ll 1/d$ and $W(d)\le 2^{\omega(d)}d^s$. For $0<z<1-s$, the contribution satisfies
\[
 \sum_{\substack{d\mid D\\T<\log d\le V}}W(d)e(d)\ll e^{-zT}\sum_{d\mid D}2^{\omega(d)}d^{-1+s+z}
 \le \exp(-zT+O_{s+z}(n^{s+z})).
\]
For $s<1/2$ take $z=(1/2-s)/2$. For $s\ge1/2$ take $z=1/\log(2n)$, so $n^{s+z}\le e n^s$. Choosing $A$ large gives an error $\ll e^{-c n^s}$ in this second case. Both estimates suffice since $M_s\ge1$.

Next choose fixed $\sigma>0$ with $s+2\sigma<1$. For $V<\log d\le\lambda_1 n$, Lemma~\ref{amp} gives
\[
 \sum_{\substack{d\mid D\\V<\log d\le\lambda_1 n}}W(d)e(d)\ll n e^{-\sigma V}\sum_{d\mid D}2^{\omega(d)}d^{-1+s+2\sigma}
 \le n\exp(-\sigma V+O_s(n^{s+2\sigma})).
\]
Here one can take $\sigma=(1-s)/4$, and the negative term dominates.

Finally for $\log d>\lambda_1n$, Lemma~\ref{entropy} gives $e(d)\ll n^3d^{-h}$. If $h\ge s+\nu$, use $W(d)\le\tau(D)d^s$. This costs at most $O(n^3\tau(D)^2e^{-\nu\lambda_1 n})$. For general $s<1$ use $W_Y(d)\le\tau(D)Y^s$ with $Y=2^{\eta n}$ and $s\eta\log 2<\lambda_1 h_*/2$. Both costs are exponentially small by the divisor bound. Together with \eqref{end} this proves the theorem.
\end{proof}

\begin{corollary}\label{trunc}
For each fixed $0<s<1$ and sufficiently small fixed $\eta>0$,
\[
 \EE[G^s\mathbf 1_{G\le 2^{\eta n}}]=M_s(1+O(e^{-c R_s(n)})).
\]
\end{corollary}
\begin{proof}
By \eqref{rank}, the missing weighted model mass is at most
$2^{-\eta n(1-s)/2}M_{(1+s)/2}$, exponentially small.
\end{proof}

\subsection*{The growth rate at a prescribed density}
\begin{theorem}\label{sharp}
Fix $\alpha\in[1/2,\xi]$. For $s>0$, sampling uniformly among all marked words of weight $k$ gives
\[
 \limsup_{\substack{n\to\infty,\ k/n\to\alpha\\1/2\le k/n<\xi}}
 \frac1n\log_2\EE G^s
 =\max(0,s-H_2(\alpha)).
\]
For primitive words the right side is an upper bound, with equality for $s\le H_2(\alpha)$.
\end{theorem}
\begin{proof}
Indeed $1\le G\le2^n$ and \eqref{end} bound the moment above by
$2^{n\max(0,s-h)+O(n/\log(2n))}$ and below by one. To attain the positive exponent take even $j$ tending to infinity and put $r=\lfloor j\alpha\rfloor$ if $\alpha<\xi$, or $r=\lfloor j\xi\rfloor-1$ otherwise. Set $n=j^2$, $k=jr$. Repeat a length-$j$ word of weight $r$ exactly $j$ times. Its fixed point is unchanged, so $b\le2^j$. Eventually $3^k/2^n\le3^{-j}$ and $G\ge(1-3^{-j})2^{n-j}$. This single word has probability at least $2^{-nH_2(r/j)}$, proving the lower bound.
\end{proof}
In particular the unrestricted comparison cannot hold uniformly above $h_*$, by \eqref{rank}. At equality the zero exponential rate alone does not imply relative moment comparison. The construction giving the positive lower bound is a proper power.

\section{A probability law depending on the period}\label{average}
The number $K$ of odd steps moves by order $n$ when the bias changes by a fixed amount. To decide whether a given $d$ divides $2^n-3^K$, however, it suffices for $(d,6)=1$ to know $K$ modulo the order of $3$ modulo $d$. For each fixed order a binomial variable approaches uniformity in residue classes for every fixed interior bias. The proof below controls the sum of errors over the divisors needed to recover a full probability law.

For $(d,6)=1$, $d>1$, write
\[
 t_d=\ord_d(3),\qquad s_d=\min\{s\ge1:2^s\bmod d\in\langle3\rangle\}.
\]
Thus $s_d$ is the order of the coset of $2$ modulo $\langle3\rangle$ in the unit group and $s_dt_d=|\langle2,3\rangle\bmod d|$. Set $s_1=t_1=1$. For an integer $m$ define
\[
 a_m(d)=\begin{cases}\ind_{s_d\mid m}/(d t_d),&(d,6)=1,\\0,&(d,6)>1,\end{cases}
 \qquad \pi_m(g)=\sum_{r\ge1}\mu(r)a_m(gr),
\]
where $\mu$ is the M\"obius function. We write $\pi_n$ for the length-dependent approximation, without assuming that it has a limit as $n$ grows. In this section the bits are independent with probability $\beta$ of a one, $0<\beta<1$, so $K$ has law $\mathrm{Bin}(n,\beta)$.

\begin{theorem}\label{profile}
The $\pi_m$ are probability measures on the positive integers with
$\sum_{g:\,d\mid g}\pi_m(g)=a_m(d)$. The sequence $m\mapsto\pi_m$ is a uniform limit in total variation of periodic probability laws. For $j=0,1,2,\ldots$,
\begin{equation}\label{rate}
 \sum_{g\ge1}(1+\log g)^j\left|\PP(G=g)-\pi_n(g)\right|
 \ll_{\beta,j} \frac{(\log n)^{2j+4}}{\sqrt n}\quad(n\ge 3).
\end{equation}
The bound is uniform on compact bias intervals in $(0,1)$. It also holds when sampling uniformly from positive rational cycles of least shortcut period $n$.
\end{theorem}
In particular the entire law changes by $O((\log n)^4/\sqrt n)$ when one fixed bias is replaced by another, although the typical weights can differ by a linear amount. The common approximation still varies with the length.

\paragraph{Sign of the cycle}
For a nonzero word, the sign of the rational fixed point is the sign of $\Delta$, while $D$ and the reduced denominator are positive by convention. If $\beta<\xi=\log_3 2$, the probability of a positive cycle tends to one. If $\beta>\xi$, the probability of a negative cycle tends to one. Both exceptional probabilities decay exponentially by binomial large deviations. At equality the two signs have limiting probability $1/2$ by the central limit theorem. Thus bias $0.8$ predominantly samples negative points. The positive-cycle assertion in the theorem uses the fair ensemble.

\paragraph{Scale of the error}
Equation~\eqref{rate} is asymptotic. At $n=10^{15}$ the bare factor $(\log n)^4/\sqrt n$ is about $0.045$, but the intermediate estimate in the proof uses $Z=\exp(40(\log n)^2)$ and has factor $(1+\log Z)^2/\sqrt n\simeq72.01$ for $j=0$, before the implicit constant. The proof gives no useful numerical accuracy at this length. We make no claim that the exponent $1/2$ in \eqref{rate} is optimal.

\paragraph{The profinite gcd law}
Let $V,J$ be independent Haar-uniform profinite integers, so each has compatible uniform reductions modulo every positive integer. For $n\ge1$ the law in the theorem is
\[
 \pi_n=\operatorname{Law}\bigl(\gcd_{(6')}(V,2^n-3^J)\bigr).
\]
The subscript means that only primes $p>3$ are included. For each such $p$ the exponent of $p$ in this gcd is the largest $a\ge1$ for which $p^a\mid V$ and $3^{J\bmod t_{p^a}}\equiv 2^n\bmod p^a$, or zero if there is no such $a$. The product is almost surely finite. Indeed the probability of including a layer $p^a$ is $a_n(p^a)$, and the convergence estimate below gives $\sum_{p>3,a\ge1}a_n(p^a)<\infty$. The first Borel--Cantelli lemma applies. This definition needs no exponentiation of the nonunit $3$ in the $3$-adic integers.

Equivalently, for $(M,6)=1$ reduce $J$ modulo $t_M$ and $V$ modulo $M$. For positive $n$, the projection of $\pi_n$ under $g\mapsto\gcd(g,M)$ has the law of
\[
 \gcd(V,2^n-3^J,M).
\]
Indeed, for each $d\mid M$, $J$ supplies the exponent congruence with probability $\ind_{s_d\mid n}/t_d$ and $V$ supplies divisibility by $d$ with probability $1/d$. These probabilities determine the projected law by finite inversion. All projections together determine the law on positive integers, since the projections onto the parts prime to six of $\lcm(1,\ldots,L)$ eventually fix any given integer coprime to six.

\begin{proof}
Write $\omega(d)$ for the number of distinct prime factors and $W_j(d)=2^{\omega(d)}(1+\log d)^j$. For any two functions $a,b$ the weighted absolute sum of the differences of their M\"obius transforms is bounded by
\begin{equation}\label{weighted}
 \sum_{d\ge1} W_j(d)|a(d)-b(d)|.
\end{equation}
Indeed $d=gr$ occurs for $2^{\omega(d)}$ squarefree choices of $r$. We justify absolute convergence and the quantitative truncations next.

For $R\ge3$, every $d$ with $t_d\le R$ divides $P_R=\prod_{i\le R}(3^i-1)$. Uniformly for $0\le u\le1/\log(3R)$,
\begin{equation}\label{euler}
 \sum_{d\mid P_R}2^{\omega(d)}d^{-1+u}
 \le\prod_{p\mid P_R}\left(1+\frac{2}{p^{1-u}-1}\right)
 \ll (\log(3R))^{C}
\end{equation}
for an absolute $C$. Up to $R^3$ use $p^u\le e^3$ and Mertens' prime harmonic bound, with $1-p^{-1+u}$ bounded below. Above $R^3$ there are $O(R^2)$ primes since $\log P_R=O(R^2)$, each contributing $O(R^{-3})$ to the logarithm. The same estimate holds with $P_R$ replaced by any positive integer of logarithm $O(R^2)$, with constants depending on that bound.

Taking $u=1/\log(3R)$ absorbs $(1+\log d)^j$ at cost $O_j((\log(3R))^j)$. Hence $\sum_{t_d\le R}W_j(d)/d\ll_j(\log(3R))^{C+j}$, with the order sums restricted to $(d,6)=1$. Dyadic summation gives
\[
 \sum_{t_d>R}\frac{W_j(d)}{d\,t_d}\ll_j R^{-1}(\log(3R))^{C+j}.
\]
In particular the defining transforms converge absolutely in every indicated weighted norm, uniformly in $m$.

Let $Z=\exp(40(\log n)^2)$. Both the model sum $\sum_{d>Z} W_j(d)a_m(d)$ and $\sum_{d\mid D,\,d>Z} W_j(d)/d$ are $O_j(n^{-1})$ for $D=|2^n-3^K|$. For the model first discard $t_d>n^2$ using the last display. For the remaining terms and for $D$ use \eqref{euler} with $R=n^2$, $u=1/\log(3n^2)$. Spend half of $u$ absorbing the logarithmic weight and use the other half to gain $Z^{-u/2}\le n^{-6}$ for $n\ge3$.

Now mix the laws $H_D$ over the binomial weight. This changes the law of $G$ by $O_{\beta,j}(n^j e^{-c_\beta\sqrt n})$ in the left side norm of \eqref{rate}, by Theorem~\ref{main} on a compact interior weight interval and the exponential binomial tail outside it. Both log variables are bounded by $n\log3$. The mixed law has divisibility probabilities $b_n(d)=\PP(d\mid D)/d$. For $(d,6)>1$ its contribution to \eqref{weighted} is exponentially small, since only $K=0$ contributes and \eqref{euler} bounds the weighted divisor sum.

For $(d,6)=1$ the congruence $3^K\equiv2^n\bmod d$ is impossible unless $s_d\mid n$, when it prescribes one class modulo $t_d$. Its probability differs from $\ind_{s_d\mid n}/t_d$ by $O_\beta(n^{-1/2})$ uniformly in $d$. Partition the integers into blocks of $t_d$ consecutive positions. The absolute difference within a block between the chosen mass and the block average is bounded by the oscillation of the masses there. By unimodality these oscillations sum to at most twice the maximal binomial atom, which is $O_\beta(n^{-1/2})$ by Stirling's formula. Consequently
\[
 \sum_{d\le Z}W_j(d)|b_n(d)-a_n(d)|
 \ll_\beta \frac{(1+\log Z)^{j+2}}{\sqrt n},
\]
since $2^{\omega(d)}\le\tau(d)$ and $\sum_{d\le Z}\tau(d)/d\le(1+\log Z)^2$. M\"obius inversion for the finite mixed law, the two tail estimates and \eqref{weighted} give \eqref{rate}.

To see positivity and normalization at any fixed integer $m$, take $n=m+l!$ with $l\to\infty$. Every fixed indicator stabilizes to its value at $m$, so the summable majorant above gives convergence of $\pi_n$ to $\pi_m$ in the weighted norm. By \eqref{rate} this is a limit of probability laws. Passing to the limit in each divisibility probability gives $a_m(d)$. Finally, for $g\le L$ the projection $g\mapsto\gcd(g,\lcm(1,\ldots,L))$ retains $g$ exactly. Applied to a random variable of law $\pi_m$, this projection is periodic in $m$ by finite inversion, and its error tends uniformly to zero by the uniform weighted bounds with $j=1$.

For fair bits, zero, imprimitive words and words with $K/n>\log_3 2$ have exponentially small total probability by the binomial tail bound and the count $\sum_{i\le n/2}2^i$ for repeated words. All remaining cycles have $n$ marks. This gives the last assertion.
\end{proof}

\begin{corollary}\label{mean}
For $j\ge1$ let $L_j(d)$ be the sum of $\prod_{i=1}^j\log p_i$ over ordered tuples of prime powers $p_i^{a_i}$, $a_i\ge1$, with least common multiple $d$. Then
\[
 \EE(\log G)^j=F_j(n)+O_{\beta,j}((\log n)^{2j+4}/\sqrt n),
 \qquad F_j(n)=\sum_{d\ge1} L_j(d)a_n(d).
\]
These moments are bounded and their Ces\`aro limits are
$\sum_{(d,6)=1} L_j(d)/(d\,|\langle2,3\rangle\bmod d|)$, with the $d=1$ term omitted.
\end{corollary}
\begin{proof}
Expand $(\log g)^j=\sum_{d\mid g}L_j(d)$, use Theorem~\ref{profile}, and average the indicators termwise by uniform convergence. Here $L_j(d)\le(\log d)^j$.
\end{proof}

\begin{corollary}\label{osc}
The limsup minus the liminf of $\EE\log G$ equals
\[
 \sum_{\substack{q=p^a,\ (q,6)=1\\s_q>1}}
       \frac{\log p}{q\,t_q}>0.170895.
\]
\end{corollary}
\begin{proof}
Along $n=l!$ every fixed indicator tends to one, and along $n=l!+1$ only $s_q=1$ terms persist. Positivity and uniform convergence give the extrema. For $q=11,13,41$ the respective $(s_q,t_q)$ are $(2,5),(4,3),(5,8)$, yielding the hand-checkable lower bound
$\log(11)/55+\log(13)/39+\log(41)/328>0.12068$.

For the stronger numerical bound the supplied program \texttt{calculations.py} sums the nonnegative terms through $q=2{,}000{,}000$. Since the unit group modulo an odd prime power is cyclic, $s_q=o_q/\gcd(o_q,t_q)$ with $o_q=\ord_q(2)$. The program obtains each order by stripping prime factors from $\varphi(q)$ when modular exponentiation permits. To bound $\log p$ below write $p=2^r x$, $1\le x<2$, and for both $x$ and $2$ use the first ten terms of $2\sum_{i\ge0}z^{2i+1}/(2i+1)$ with $z=(x-1)/(x+1)$ for the argument in question. Rounding each term and each final summand down to multiples of $10^{-16}$ gives $63222$ contributions totaling $0.1708952187432854$. No bound on the omitted tail is needed.
\end{proof}
For instance $13\mid G$ has limiting probability $1/39$ along multiples of four and is impossible at other lengths. The limiting statement need not be an equality at finite length.

\subsection*{The proportion with no cancellation}
\begin{theorem}\label{share}
Let $u_n$ be the proportion of positive rational cycles of least period $n$ whose fraction $B(w)/D$ is already reduced. For all sufficiently large $n$,
\[
 0.8636<u_n<0.9153,\qquad
 \limsup_{n\to\infty}u_n-\liminf_{n\to\infty}u_n>0.0345 .
\]
The same bounds hold for the probability of $G=1$ under independent bits of any fixed bias in $(0,1)$, with both signs included.
\end{theorem}
\begin{proof}
Theorem~\ref{profile} reduces both claims to bounds with strict margins for $\pi_n(1)$. For a finite set $S$ of primes greater than three, put
\[
 U_S(n)=\sum_{d\mid\prod_{p\in S}p}\mu(d)a_n(d).
\]
This is the probability of avoiding all the primes in $S$. By the union bound,
\[
 U_S(n)-\sum_{\substack{p>3\\p\notin S}}a_n(p)\le\pi_n(1)\le U_S(n).
\]
We first bound the omitted infinite tail for $X=2{,}000{,}000$:
\begin{equation}\label{tail}
 \sum_{p>X}\frac1{p\,t_p}<0.0004.
\end{equation}
Partition into intervals $(x,4x]$, $x=4^jX$, $j\ge0$. At a fixed order $t\le\sqrt{x}$ at most $t\log3/\log x$ primes in the interval divide $3^t-1$. Summing their contributions costs at most $\log3/(\sqrt{x}\log x)$. For larger orders bound $1/t_p$ by $1/\sqrt{x}$. In $(y,2y]$ the primes divide $\binom{2y}{y}\le4^y$, so the sum of their reciprocals is at most $2\log2/\log y$. Use $y=x,2x$ and sum the resulting geometric majorant. The total is at most $2(\log3+4\log2)/(\sqrt X\log X)<0.0004$, using $\log3<1.1$, $\log2<0.7$, $\sqrt X>1400$ and $\log X>14$.

For the finite calculation take
\[
 S=\{5,7,11,13,17,19,23,31,37,41,61,67,89\}.
\]
The program \texttt{shares.py} computes $t_d$ as the lcm of the prime orders. To find $s_d$, test the divisors $r$ of $\lcm_{p\mid d}(p-1)$ in increasing order. The classes for $J$ solving $3^J=2^r\bmod p$ must exist at every prime and agree modulo each pairwise gcd of orders. This is necessary and sufficient by the Chinese remainder theorem. Summing the $2^{13}$ terms gives a period $1980$. The value depends only on $\gcd(n,1980)$, so 36 evaluations suffice. Exact rational bounds are
\[
\begin{aligned}
 0.87503228&<\min U_S=U_S(20)<0.87503230,\\
 0.91524170&<\max U_S=U_S(11)<0.91524172,\\
 0.91523643&<U_S(1)<0.91523644 .
\end{aligned}
\]
A second evaluation averages the products of $(1-1/p)$ for the active primes over $J\bmod7920$. For $3<p\le X$, $p\notin S$, rounding every $1/(pt_p)$ upwards to a multiple of $10^{-16}$ gives a sum below $0.01099554$. Restricted to $s_p=1$, equivalently $2^{t_p}=1\bmod p$, it is below $0.00521318$.

It follows that $\pi_n(1)>0.87503228-0.01099554-0.0004>0.8636$, while the maximum bound gives the other side. Along $n=l!+1$ only primes with $s_p=1$ in the finite sum eventually contribute. Along $n=l!+20$ the upper bound is $U_S(20)$ for large $l$. The difference is at least
\[
 0.91523643-0.00521318-0.0004-0.87503230>0.0345 .
\]
\end{proof}

\section{A census after removing Mersenne factors}\label{mersenne}
The count in Corollary~\ref{allocation} fixes one denominator. We now ask how much of that denominator can be removed while still identifying the period and weight. Put
\[
 \Lambda_M=\lcm_{1\le i\le M}(2^i-1),\qquad
 f_M(x)=\frac{x}{\gcd(x,\Lambda_M)},\qquad
 R=\gcd(D,\Lambda_M),\quad c=f_M(D).
\]
Here $R$ and $c$ need not be coprime. For instance, a prime dividing $\Lambda_M$ can occur to a higher power in $D$. For a cycle of denominator $b=D/G$ define
\[
 Z=\frac{\gcd(D,\Lambda_M)}{\gcd(b,\Lambda_M)}.
\]
The numerator and denominator in this ratio are the common factors before and after reduction. At every prime the change in valuation lies between zero and the valuation of $G$. In particular
\begin{equation}\label{recovery}
 Z\mid G,\qquad Z=G\ \Longleftrightarrow\ f_M(b)=c
 \ \Longleftrightarrow\ (G,c)=1 .
\end{equation}
For the last equivalence, if $p\mid c$ then removing even one factor $p$ from $D$ lowers the exponent of $p$ left after division by the gcd. Primes outside $c$ leave no exponent to lower.

Choose $n$ uniformly among the integers $N/2<n\le N$, then choose a positive rational cycle uniformly among those of least period $n$. Let $k$ be its weight. A statement about the sampled pair refers to the resulting marginal law of $(n,k)$, with each cycle counted once. This distinction matters because the weights concentrate near $n/2$.

\begin{theorem}\label{classes}
Fix $1\le\beta<5/4$, set $M=\lfloor N^\beta\rfloor$ and $\sigma=(5-4\beta)/6$. Except on a set of pairs of probability $O_\beta(N^{-\sigma}(\log N)^3)$, the following statements hold for large $N$.
\begin{enumerate}
\item $\log R\le\eta n/(\log n)^2$ with $\eta$ as in Theorem~\ref{main} for $\eps=1/4$, and $c=2^{n-o(n)}$.
\item Among cycles of either sign of least period below $2n$, the complete list of reduced denominators with $f_M(b)=c$ is
\[
  b=D/g,\qquad g\mid R,\qquad (g,c)=1 .
\]
Every such cycle has period $n$, weight $k$ and positive sign. For each listed $b$ its count is given by \eqref{count}, with relative error $O(e^{-c_0(\log n)^2})$ for some $c_0>0$.
\item The total count in this class is
\begin{equation}\label{classcount}
 \sum_{\substack{b\ge1,\ (b,6)=1\\f_M(b)=c}}
 C_{\rm prim}(b,2n-1)
 =\frac1n\binom nk\frac{\varphi(c)}{c}
 \bigl(1+O(e^{-c_0(\log n)^2})\bigr),
 \qquad \frac{\varphi(c)}c\ge 1-N^{-1/4}.
\end{equation}
\end{enumerate}
Without discarding any pairs, the probability that $Z\ne G$ is $O((\log N)/\sqrt N)$, and
\begin{equation}\label{lost}
 0\le\EE\log G-\EE\log Z\ll\frac{(\log N)^2}{\sqrt N},
 \qquad
 \lim_{N\to\infty}\EE\log Z
 =\sum_{\substack{q=p^a,\ a\ge1\\p>3}}
 \frac{\log p}{q\,|\langle2,3\rangle\bmod q|}.
\end{equation}
\end{theorem}
Thus a single class contains almost all cycles at the sampled period and weight, and among shorter periods there are no cycles at all in that class. The estimates average over the stated choice of lengths. They do not assert this for every length or for the fixed weight $\lfloor n/2\rfloor$.

\subsection*{An overlap estimate near the central weights}
For $W=\lceil\sqrt N\log N\rceil$, let $\mathcal S$ consist of integer pairs in the indicated length range with $|2k-n|\le W$. We prove
\begin{equation}\label{strip}
 \sum_{(n,k)\in\mathcal S}\log\gcd(|2^n-3^k|,\Lambda_M)
 \ll_\beta N^{5/2-\sigma}\log N .
\end{equation}
For $M=N$ the right side is $O(N^{7/3}\log N)$. A bound of order $N^{8/3}$ for the full square would exceed even the trivial bound on this strip. We adapt the product argument for small subgroups of Matthews and Pappalardi \cite{Matt,Pap} to differences of pairs within the strip.

For each $q=p^a\mid\Lambda_M$, $p>3$, let $I(q)$ count the pairs with $q\mid2^n-3^k$. Each such prime power contributes $I(q)\log p$ to the sum. The total weight $\sum_q\log p$ is at most $\log\Lambda_M=O(M^2)$. For $2\le H\le|\mathcal S|$ we claim
\[
 \sum_{I(q)\ge H}\log p
 \ll \frac{N^2W}{H^{3/2}}+\frac{N^2}H .
\]
Partition the rectangle in coordinates $(n,2k-n)$ into $s^2$ equal rectangles with $s=\lfloor\sqrt{H/2}\rfloor$. Two hits for each such $q$ fall in the same rectangle. Their nonzero difference $(u,v)$ in the original coordinates satisfies
\[
 |u|\ll N/\sqrt H,\qquad |2v-u|\ll W/\sqrt H,
 \qquad 2^u\equiv3^v\pmod q .
\]
Therefore $q$ divides the nonzero integer
$|2^{u_+}3^{v_-}-2^{u_-}3^{v_+}|$,
where $x_\pm=\max(\pm x,0)$. There are $O((N/\sqrt H)(1+W/\sqrt H))$ possible differences, each giving an integer of logarithm $O(N/\sqrt H)$. Their product accounts for every prime power claimed, since at each prime the largest power accounts for all lower powers. This proves the bound.

Take $H_0=N^{2\sigma}$. The contribution from $I(q)<H_0$ is $O(M^2H_0)$. Grouping the rest in doubling intervals starting at $H_0$ gives
\[
 O\left(\frac{N^2W}{\sqrt{H_0}}+N^2\log N\right).
\]
Together these give \eqref{strip} since $2\beta+2\sigma=5/2-\sigma$.

\subsection*{Proof of Theorem~\ref{classes}}
As in Theorem~\ref{profile}, the weight distribution at each length differs from the fair binomial law by exponentially little in total variation. Thus each pair has probability $O(N^{-3/2})$, and the probability outside $\mathcal S$ is $O(e^{-c_1(\log N)^2})$ by the binomial tail bound. On $\mathcal S$ we have $D=2^n(1+O(e^{-c_2 n}))$. Multiplying \eqref{strip} by the maximal pair probability and applying Markov's inequality at $\eta n/(\log n)^2$ proves part 1.

To control the possible loss in \eqref{recovery}, put
\[
 U(c)=\sum_{p\mid c}1/p,\qquad V(c)=\sum_{p\mid c}\frac{\log p}{p-1}.
\]
For fixed $p>3$ put $q=p^{1+v_p(\Lambda_M)}$. If $p\mid c$, then $q\mid D$ and $\ord_q(2)>M$, by the definition of the lcm. For each $k$ at most one $n$ in the interval can satisfy $2^n\equiv3^k\bmod q$. The maximal pair probability gives $\PP(p\mid c)\ll N^{-1/2}$. Summing for $p\le N^2$ gives
\[
 \EE U(c)\ll(\log N)/\sqrt N,\qquad
 \EE V(c)\ll(\log N)^2/\sqrt N,
\]
including the larger primes, whose combined contribution to either sum is $O(1/N)$ because $\log c\le N\log 2$.

At each pair in the strip, replace $G$ by $H_D$ by Theorem~\ref{main}, with error $O(Ne^{-c_3\sqrt N})$ even for quantities bounded by $O(N)$. Under this model the chance of a common prime with $c$ is at most $U(c)$, and the mean of $\log(G/Z)$ is bounded by $V(c)$ by summing $\sum_{i\ge1}p^{-i}$ at each prime of $c$. Outside the strip use $\log G\le N\log 2$. This proves the recovery estimate and the first part of \eqref{lost}. The limit follows from Corollary~\ref{mean} at $j=1$, by differencing Ces\`aro sums at $N$ and $\lfloor N/2\rfloor$.

Finally $1-\varphi(c)/c\le U(c)$, so the probability of failure of the last inequality of \eqref{classcount} is $O(N^{-1/4}\log N)$. On the remaining good pairs $c$ satisfies the \hyperref[separation]{period separation criterion} with $\tau=1/4$. Every candidate denominator is a multiple of $c$, so any cycle of period below $2n$ must have the specified pair and hence $b\mid D$. Now \eqref{recovery} gives exactly the listed possibilities. Part 1 places every $g\mid R$ within the relative census, which proves existence and part 2. Summing the positive main terms preserves the uniform relative error. Their arithmetic factor is
\[
 \frac1D\sum_{\substack{g\mid R\\(g,c)=1}}\varphi(D/g)
 =\PP((H_D,c)=1)=\frac{\varphi(c)}c,
\]
by reduction of the uniform residue modulo $c$. This proves part 3. \hfill$\square$

\section{Finite checks and other multipliers}\label{checks}
The program \texttt{verify.py} enumerates the marked words of lengths 2 through 22, including repetitions. Through length 13 it independently checks the numerator formula and follows the rational orbit in exact arithmetic. A second program, \texttt{necklaces.cpp}, visits one representative of each binary necklace through length 30 and weights it by its least period. This accounts for $2{,}147{,}483{,}644$ marked words of lengths 2 through 30. The counts and numerical summaries agree across all 273 overlapping length-weight pairs. Both use the same affine recurrence. A third program, \texttt{direct.cpp}, evaluates the defining sum for each word by tabulating the contributions of two blocks of at most 15 bits. Without using rotations, it reproduces all $2{,}031$ nonzero histogram entries across $493$ length-weight pairs.

The table shows central weights $k=n/2$. The last column is the exact total variation distance rounded to six decimal places, using model counts $\varphi(D/g)$ out of $D$ for cancellation $g$.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$ & $D$ & Words & $G=1$ & Distance\\
\midrule
 8 &175 &70 &40 &0.137143\\
12 &3367 &924 &720 &0.027189\\
16 &58975 &12870 &8544 &0.024423\\
20 &989527 &184756 &141240 &0.002936\\
22 &4017157 &705432 &674674 &0.000123\\
24 &16245775 &2704156 &1649136 &0.004387\\
26 &65514541 &10400600 &10321298 &0.000014\\
28 &263652487 &40116600 &34292132 &0.000103\\
30 &1059392917 &155117520 &132824220 &0.000102\\
\bottomrule
\end{tabular}
\end{center}
These data check conventions and identities. Theorem~\ref{main} is asymptotic and the bound \eqref{explicit} is vacuous at the displayed lengths. The table cannot test its asymptotic rate. Among the theorem and corollary statements, the numerical bounds in Corollary~\ref{osc} and Theorem~\ref{share} use computer assistance.

\subsection*{Observed counts and local errors}
The next table uses $m=\lfloor n/2\rfloor$ and $b=B_n$. The prediction is $\binom nm\varphi(b)/(nb)$ rounded to two decimals. The observed counts are exact, obtained by removing repetitions and dividing by $n$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$n$ & $b$ & $C_b(n,m)$ & Prediction\\
\midrule
24 & 16245775 & 68714 & 69031.34\\
25 & 33022991 & 207805 & 207815.48\\
26 & 65514541 & 396973 & 396968.67\\
27 & 132623405 & 569948 & 568479.51\\
28 & 263652487 & 1224719 & 1224732.65\\
29 & 532087943 & 2674440 & 2674439.99\\
30 & 1059392917 & 4427474 & 4427775.31\\
\bottomrule
\end{tabular}
\end{center}
For $p=13$ the count is $396{,}973$. The leading term $\sqrt{2/\pi}\,b/(\log_2 b)^{3/2}$ gives $395{,}082$ rounded to the nearest integer. Keeping the exact binomial and totient factors in \eqref{count} gives $396{,}969$. These are approximations at different stages of the same calculation. The program \texttt{family\_check.py} also tests \eqref{grid} for every grid size with $(2p+1)^L>4^p$ and every suffix for primes through $13$. For each prime through $157$ it tests the least such $L$ with an alternating suffix and follows a surviving word around its cycle.

For a separate comparison with \eqref{local}, take $(n,k)$ equal to $(26,13)$, $(28,12)$, $(28,14)$, $(30,12)$, $(30,15)$ and $(30,18)$. Across the 23 divisors $g\le100$ counted with their sectors for which $\binom nk\varphi(D/g)/D\ge1000$, the largest relative error in the marked count is below $0.83\%$, at $(30,18,35)$. No assertion of uniform numerical accuracy at these lengths is intended.

\subsection*{Primitive moments and the exceptional starts}
The program \texttt{phase\_check.py} enumerates every nonzero starting phase for each modulus $5\le d\le161$ coprime to six and all $3^{l-1}$ paths of interior sums. It tests the inverse formula of Lemma~\ref{amp} directly on 314,784 pairs of starts and paths. It also checks the compulsory hit and the count in \eqref{records}. The argument for arbitrary $d$ uses integer lifting, independently of this test.

The program \texttt{check.py} starts from a histogram of marked words, generated by weighting each binary necklace by its least period. To recover primitive counts at $(n,k)$, subtract the contributions from each proper repetition count $r\mid\gcd(n,k)$, $r>1$. A primitive base of length $n/r$ retains its reduced denominator under repetition, so its cancellation is multiplied by $D/(2^{n/r}-3^{k/r})$. Each primitive marked base contributes one marked repeated word.

The following rows use $k=k_n=\lfloor n\xi\rfloor$, with $\mathcal C_n$ the positive cycles of this weight and least period $n$ counted up to rotation. The last column is the full sum $\sum_{C\in\mathcal C_n} b(C)^{-\hstar}$, with no cutoff.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$&$k$&Primitive words&Minimum $b$&Full sum\\
\midrule
10&6&200&59&0.187798\\
15&9&4\,995&2\,617&0.065746\\
20&12&125\,760&295&0.085544\\
25&15&3\,268\,750&768\,221&0.037167\\
27&17&8\,436\,285&5&0.984537\\
30&18&86\,488\,020&295&0.157836\\
\bottomrule
\end{tabular}
\end{center}
For instance, at $(27,17)$ the 54 marked words with $G=1{,}015{,}513$ give two cycles of denominator five. Their minima are $187/5$ and $347/5$, as direct iteration verifies. The 68 sectors through length 30 yield 541 divisor tests of the cyclic deletion count. Direct summation checks all 56,161 words in the range through length 16. These checks concern finite identities only and play no role in the proofs.

At $n=30$ and $s=0.9$, the full weighted absolute difference in \eqref{wcompare} divided by $M_s$, for primitive words, is $13.48\%$, $18.65\%$, $11.24\%$ and $15.93\%$ at weights $15,16,17,18$, respectively. These periods are far from the asymptotic regime for moments. In particular, accurate counts for small $g$ need not imply comparable accuracy after weighting the tail.

\subsection*{Finite verification of the period cutoff}
For the two ranges following Corollary~\ref{asymp}, the program \texttt{period\_check.py} tests all $887$ distinct lengths $n$. It stores every exponent $1\le j<2n$ by the residue of $2^j$ modulo $B_n$ and matches these residues against $3^r$ for $1\le r\le j$. Apart from $(n,m)$, the only matches are
\[
\begin{array}{c@{\qquad}l}
 n & (j,r)\\ \midrule
 4 & (5,4),\ (6,6),\ (7,2)\\
 5 & (7,5),\ (8,1),\ (9,8)\\
 9 & (13,1),\ (14,11).
\end{array}
\]
For each match the program enumerates all $\binom jr$ words and evaluates $B(w)$ by updating $B\gets3B+2^i$ at each one in increasing order of position $i$, starting at zero. None of the $442$ words has reduced denominator $|2^j-3^r|/\gcd(B(w),|2^j-3^r|)=B_n$. This excludes every competing pair. Since $2^n>3^m$, all cycles at the remaining pair are positive.

\subsection*{Denominators after removing Mersenne factors}
The program \texttt{mersenne\_check.py} uses the primitive counts above. Here $M=n$ for each row. The last column counts cycles of the stated pair with $f_n(b)=c$.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$n$ & $k$ & $R$ & $c$ & All cycles & Same quotient\\
\midrule
22 & 11 & 23 & 174659 & 32065 & 32065\\
26 & 13 & 1 & 65514541 & 400023 & 396973\\
28 & 14 & 49 & 5380663 & 1432613 & 1428765\\
30 & 15 & 6611 & 160247 & 5170575 & 4878364\\
30 & 16 & 73 & 14119111 & 4847208 & 4753732\\
\bottomrule
\end{tabular}
\end{center}
For each row, a direct test of $c\mid2^j-3^r$ for $1\le r\le j<2n$ gives only $(n,k)$. The same program checks \eqref{recovery} for all positive primitive atoms through length $30$ in the sample windows $N=16,20,24,28,30$. At $N=M=30$ the probability of exact recovery is $0.992478$ to six places, using the two successive uniform choices of Theorem~\ref{classes}. These checks use no asymptotic threshold.

\subsection*{A finite projection at seven lengths}
Take $M=25025=5^2\cdot7\cdot11\cdot13$, with $t_M=60$. Put $G_M=\gcd(G,M)$ and let $\pi_n^{(M)}$ be the projection of $\pi_n$ onto divisors of $M$. Its mass at one equals
\[
 \frac1{60}\sum_{j=0}^{59}\frac{\varphi(d_j)}{d_j},
 \qquad d_j=\gcd(2^n-3^j,M).
\]
This is the probability of no cancellation \emph{among primes dividing $M$} in the model. Cancellation at other primes remains possible. The last three columns below are certified upper bounds on $\TV(G_M,\pi_n^{(M)})$ at three biases, with the first argument denoting its law.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$ & $\pi_n^{(M)}(1)$ & $\beta=0.2$ & $\beta=0.5$ & $\beta=0.8$\\
\midrule
30 & $351/385$ & $0.007582178$ & $0.002384703$ & $0.020848164$\\
100 & $44433/50050$ & $0.005458758$ & $0.002210158$ & $0.005453840$\\
300 & $22257/25025$ & $0.001094868$ & $0.000634253$ & $0.001094868$\\
1000 & $44433/50050$ & $0.000255109$ & $0.000171456$ & $0.000255109$\\
1001 & $389/420$ & $0.000000284$ & $0.000000012$ & $0.000001455$\\
1002 & $351/385$ & $0.000158313$ & $0.000089453$ & $0.000201936$\\
1003 & $389/420$ & $0.000001459$ & $0.000000012$ & $0.000000005$\\
\bottomrule
\end{tabular}
\end{center}
The program \texttt{projection.cpp} propagates the distribution of
$(2^{-j}B(w_0\ldots w_{j-1})\bmod M,K_j\bmod60)$, where $K_j=\sum_{i<j}w_i$. An appended bit $b$ sends $(x,h)$ to $((3^b x+b)/2,h+b)$ in the respective residue rings. Start at $(0,0)$ and round each new mass down to a multiple of $2^{-61}$. Positivity preserves coordinatewise lower bounds. The missing probability $\delta$ is at most $nM\cdot60\cdot2^{-61}$. Aggregating by $\gcd(x,2^n-3^h,M)$ preserves this error, so adding $\delta/2$ to half the computed absolute difference sum gives a rigorous upper bound. The table addresses only this projection.

At $n=1000$ all three distances are below $0.0003$. Yet the projected model mass at one rises from about $0.888$ to $0.926$ in the next step. The agreement across biases is compatible with substantial variation across lengths. At bias $0.8$ the cycles are predominantly negative.

\subsection*{Other odd multipliers}
\begin{theorem}\label{odd}
Fix an odd integer $q\ge3$. Replace the odd branch by $(qx+1)/2$, the powers of $3$ in $B$ by powers of $q$, and $D$ by $|2^n-q^k|$. Theorem~\ref{main} and Corollary~\ref{allocation} hold with constants allowed to depend on $q$, using the positive side $2^n>q^k$ for the census of $qx+b$ systems. The independent-bit assertion of Theorem~\ref{profile} holds with $(d,2q)=1$, $t_d=\ord_d(q)$ and $s_d$ the order of $2$ modulo $\langle q\rangle$ in the unit group. The fair-bit law also applies to uniform cycles of least period $n$ of the predominant sign, positive for $q=3$ and negative for $q\ge5$.
\end{theorem}
\begin{proof}
For $k\ge1$, $D$ is coprime to $2q$. The rotation formula and parity reconstruction use only oddness of $q$. A mixed pair has contributions differing by $4^j q^{S_j}$. In the phase argument, use $4y'\equiv q^Xy$ and threshold $d/(q^2+4)$. Below threshold at both ends the relation lifts to an equality, and the odd multiplier again forces a hit in $\lceil\log_4 d\rceil+1$ phases. The bounded integers recording a wrap in Lemma~\ref{amp} now have $O_q(1)$ possible values. The contraction at hits uses $\cos(\pi/(q^2+4))<1$. The largest block numerator of length $r$ is $(q^r-2^r)/(q-2)<q^r$, so Lemma~\ref{large} uses $r=\lfloor\log_q d\rfloor$. In the relative sieve choose $A$ with $3\log q$ on the right of its defining inequality. There are $O_q(n)$ prime factors, so polynomial prefactors change only by constants depending on $q$.

In \eqref{euler} take $P_R=\prod_{i\le R}(q^i-1)$, still of logarithm $O_q(R^2)$. The rest of the inversion uses only this estimate, the coset condition and binomial probabilities. The case $K=0$ remains exponentially rare. The sign cutoff is now $\log_q 2$. At fair bias the opposite sign and all proper powers have exponentially small probability, proving the last assertion.
\end{proof}
For example, at $n=20$ the program \texttt{multipliers.py} obtains the following total variation distances for marked words, rounded to six decimals.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$q$ & $k=6$ & $8$ & $10$ & $12$ & $14$\\
\midrule
3&0.002691&0.011945&0.002936&0.013009&0.008292\\
5&0.010949&0.042573&0.002855&0.006466&0.055287\\
7&0.053260&0.039914&0.033446&0.039658&0.053487\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Comparison with multiplier one}
Replace $3$ by $1$ and sample all $2^n$ words uniformly, without conditioning on weight. Now $D=2^n-1$ and $B=\sum_{i=0}^{n-1}w_i2^i$ ranges once over $0,\ldots,D$. Modulo $D$ this gives one extra copy of zero. Thus
\[
 \operatorname{Law}(G)=\frac D{D+1}\operatorname{Law}(H_D)+\frac1{D+1}\delta_D,
 \qquad \TV(G,H_D)=\frac{D-1}{D(D+1)},
\]
since $\PP(H_D=D)=1/D$. For odd $d>1$ the model probability of divisibility is $\ind_{\ord_d(2)\mid n}/d$. The denominator is independent of weight here. In Theorem~\ref{profile}, the extra factor $1/t_d$ comes from the probability that the exponent of $3$ falls in the required residue class modulo $t_d$.

\section{What the moment bounds leave open}
For the original map the decisive event is $G=D$. The $1/D$ heuristic of Tao \cite{Tao} is much smaller than the absolute error of Theorem~\ref{main}. At $k_n=\lfloor n\xi\rfloor$, one primitive integer cycle would contribute $n/\binom{n}{k_n}=2^{-nh_*+O(\log n)}$ to the marked probability. This is the exponential scale allowed by Lemma~\ref{entropy}.

For clarity, whenever $1/2\le k/n<\xi$, the Baker--W\"ustholz bound for a nonzero linear form in the logarithms of fixed algebraic numbers \cite{BW} gives $n\log2-k\log3\ge n^{-C_0}$ for large $n$ (see also \cite[(3.3), p.~42]{Lag}). The coefficients are bounded by $n$ and the form cannot vanish by unique factorization. Since $1-e^{-x}\ge\frac12\min(x,1)$ for $x\ge0$, we have
\begin{equation}\label{baker}
 D=2^n(1-e^{-(n\log2-k\log3)})\ge 2^n n^{-C}
\end{equation}
for some absolute $C$. Thus one cycle at $b=1$ could already attain the exponential upper rate of Theorem~\ref{sharp} at $\alpha=\xi$ for $s>h_*$.

\subsection*{A question about primitive words}
For some fixed $h_*<s<1$ and every sequence $k/n\to\xi^-$, consider the open condition
\begin{equation}\label{M}
 \EE_{\rm prim}G^s=2^{o(n)}. \tag{M}
\end{equation}
Corollary~\ref{trunc} and \eqref{rank} confine the issue to the large values $G>2^{\eta n}$. Indeed \eqref{M} would imply that every primitive word along such a sequence satisfies
\[
 b\ge 2^{(1-h_*/s-o(1))n},
\]
by $G^s\le\binom nk\EE_{\rm prim}G^s$ and \eqref{baker}.

For the particular weight $k_n$, \cite[Section 6]{Fixed} conjectures
$\log\max_{\rm prim}G\le\log\binom{n}{k_n}+o(n)$.
By Stirling and \eqref{baker}, the corresponding gap in bits per step is $1-h_*=0.050044\ldots$. Condition \eqref{M} at a single $s<1$ gives a weaker pointwise exponent on this line. If it held for a sequence of fixed orders tending to one, taking the limit in the resulting bounds for $\limsup n^{-1}\log_2\max_{\rm prim}G$ would give that conjecture. A maximum bound alone does not supply the distributional estimate used here.

\subsection*{The critical weight}
Put $\gamma_n=n\log 2-k_n\log 3$. The next argument only considers $n$ large enough that $k_n\ge n/2$. Let $\mathcal C_n$ be the set of primitive positive cycles with length $n$ and weight $k_n$, each counted once. For fixed $\eta>0$ define
\[
 \Z_n(s,\eta)=\sum_{\substack{C\in\mathcal C_n\\G(C)>2^{\eta n}}} b(C)^{-s}.
\]
For comparison with the full moment, if $N_n$ is the number of primitive marked words at $(n,k_n)$, then
\[
 \Z_n(s,\eta)=\frac{N_n}{nD^s}\EE_{\rm prim}
 \left[G^s\mathbf 1_{G>2^{\eta n}}\right].
\]

\begin{lemma}\label{gap}
At any fixed reduced denominator $b$, along a sequence of distinct positive cycles the gaps $n\log 2-k\log 3$ tend to zero. In particular, eventually $k=k_n$.
\end{lemma}
\begin{proof}
We give the elementary summability argument needed here, related to \cite{Aggregate,Clock}. Let $A$ be the set of positive periodic numerators at denominator $b$. On $A$ the map $T_b$ is a permutation. For $u\in A\cap[2^j,2^{j+1})$, the length-$j$ parity word identifies $u$, since equal words force $2^j\mid3^r(u-v)$ for their common weight $r$. Fix $1/2<z<\xi$. At most $2^{jH_2(z)}$ words have more than $zj$ ones, by the Bernoulli argument in Lemma~\ref{entropy}. For the other words $w$ the images
\[
 T_b^j(u)=(3^ru+bB(w))/2^j\le(2+bj)3^{zj}
\]
are distinct positive integers. Dividing the two counts by $2^j$ gives a summable bound since $3^z<2$. Hence $\sum_{u\in A}1/u<\infty$. Each cycle has positive gap $\sum_{u\ {\rm odd}}\log(1+b/(3u))$ by multiplying its successive ratios. Disjointness gives convergence of the sum of gaps. Eventually the gap is below $\log3$, forcing the claimed weight.
\end{proof}

\begin{corollary}[Conditional finiteness]\label{test}
Fix $0<\eta<1$. If along every sequence $n\to\infty$ with $\gamma_n\to0$ one has
\begin{equation}\label{condition}
 \limsup \Z_n(\hstar,\eta)<1,
\end{equation}
then there are only finitely many positive integer cycles. If instead $\Z_n(\hstar,\eta)\to0$ along all such sequences, then there are only finitely many positive cycles at each fixed reduced denominator. Hypothesis \eqref{M} implies this latter condition.
\end{corollary}
\begin{proof}
If infinitely many cycles exist at a fixed $b$, their lengths are unbounded. Take a sequence of increasing lengths and apply Lemma~\ref{gap}. For large $n$, $G=D/b>2^{\eta n}$ by \eqref{baker}. Each such cycle contributes $b^{-\hstar}$, equal to one for $b=1$. This proves the two implications. For the last assertion use $N_n\le 2^{n\HH(k_n/n)}=2^{n\hstar+O(1)}$ and $D\ge 2^n n^{-C}$. On the tail,
$G^{\hstar}\le 2^{-\eta n(s-\hstar)}G^s$.
Hence \eqref{M} gives $\Z_n(\hstar,\eta)\le 2^{-\eta n(s-\hstar)+o(n)}$.
\end{proof}

\paragraph{The unresolved step}
Unconditionally the same computation using \eqref{end} gives only
$\Z_n(\hstar,\eta)\le 2^{O(n/\log(2n))}$. This permits a contribution of one. For $s<\hstar$, the factor $N_n/(nD^s)$ grows exponentially, so the relative moment comparison alone cannot exclude a single integer cycle either. Condition \eqref{condition} is a proposed sufficient condition, with no claim that it follows from a standard conjecture. Finiteness would still allow exceptional cycles and gives no conclusion on divergent orbits.

\subsection*{Localization above the entropy threshold}
\begin{corollary}\label{reciprocal}
Fix $\hstar<s\le1$ and $1+\hstar-s<v<1$. For every sufficiently large $n$,
\[
 \sum_{\substack{C\in\mathcal C_n\\b(C)>\exp(n^v)}}b(C)^{-s}\le \exp(-c_{s,v} n^v).
\]
At $s=1$ one can take $v=0.95$. At $s=0.97$ one can take $v=0.98$.
\end{corollary}
\begin{proof}
For $b\mid D$ the number of cycles at $b$ is bounded by the number of marked words with $D/b\mid G$. Lemma~\ref{entropy}, $\binom n{k_n}\le 2^{nh}$ for $h=\HH(k_n/n)$, and \eqref{baker} give an upper bound $n^{O(1)}b^h$. Since $h=\hstar+O(1/n)$ and $b\le2^n$, we may use $\hstar$ in place of $h$. Taking $0<z<v-1+s-\hstar$ bounds the large-denominator sum by
\[
 n^{O(1)}e^{-z n^v}\sum_{b\mid D} b^{-s+\hstar+z}
 \le n^{O(1)}\exp\{-z n^v+O_{s,z}(n^{1-s+\hstar+z})\}
\]
by \eqref{rank}. The exponent $1-s+\hstar+z$ is strictly smaller than $v$.
\end{proof}

\paragraph{The small-denominator end}
The companion note \cite{Periods} proves a complementary estimate. For fixed $0\le s\le1$ and $\alpha_s=1/(2\hstar-s)$, the sum at $b(C)\le n^{\alpha_s}$ is $O((\log n)^{-1/2})$ outside a set of lengths of density zero. Combining that estimate with Corollary~\ref{reciprocal} for $\hstar<s\le1$ localizes the full sum, up to that additive error, to $n^{\alpha_s}<b(C)\le\exp(n^v)$ at almost every length. None of the preceding proofs uses this companion estimate.

All integer cycles could occur at exceptional lengths. Moreover, for $s>\hstar$ the conversion from cycle weights to the primitive moment multiplies by $nD^s/N_n=2^{(s-\hstar)n+O(\log n)}$ on the critical line. An additive error tending to zero in the cycle sum is therefore insufficient for \eqref{M}.

\section*{Use of AI tools}
This paper was prepared with AI assistance, using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. The author has reviewed the content and takes full responsibility for it.

\end{document}